\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=26mm,headheight=15pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,graphicx,booktabs,array}
\usepackage{xcolor}
\definecolor{ink}{RGB}{91,29,52}
\usepackage[colorlinks=true,allcolors=ink,bookmarksnumbered=true]{hyperref}
\hypersetup{pdfauthor={Dr Raj Kadiwar},pdftitle={Integral Tate classes on products of elliptic curves over finite fields},pdfsubject={Preprint. Version 1, 2 January 2027.}}

\newsavebox{\formulaBox}
\newlength{\formulaLimit}
\newcommand{\dispeq}[2]{%
  \par\addvspace{7pt}\begingroup\noindent
  \setlength{\formulaLimit}{\linewidth}%
  \if\relax\detokenize{#2}\relax\else\addtolength{\formulaLimit}{-4em}\fi
  \sbox{\formulaBox}{$\displaystyle #1$}%
  \ifdim\wd\formulaBox>\formulaLimit
    \typeout{FITTED \the\inputlineno: \the\wd\formulaBox, limit \the\formulaLimit}%
    \makebox[\linewidth][c]{\resizebox{\formulaLimit}{!}{\usebox{\formulaBox}}}%
  \else\makebox[\linewidth][c]{\usebox{\formulaBox}}\fi
  \llap{#2}\par\endgroup\addvspace{7pt}}
\newcommand{\CorrespondenceEmail}{raj@kadiwar.com}
\newcommand{\ResearcherORCID}{https://orcid.org/0009-0004-8999-0262}
\hypersetup{pdfinfo={AuthorGivenName={Raj},AuthorFamilyName={Kadiwar},AuthorAffiliation={Independent Researcher, London, United Kingdom},AuthorORCID={\ResearcherORCID},AuthorEmail={\CorrespondenceEmail},Version={1}}}
\definecolor{titleInk}{RGB}{14,52,81}
\definecolor{titleSea}{RGB}{0,90,88}
\begin{document}
\thispagestyle{plain}
\begin{center}
\vspace*{-24.31pt}
{\small\color{titleSea}\textsc{Preprint}\enspace $\cdot$\enspace Version 1\enspace $\cdot$\enspace 2 January 2027}\par
\vspace{6pt}
{\LARGE\bfseries\color{titleInk}Integral Tate classes on products\\of elliptic curves over finite fields\par}
\vspace{12pt}
{\large\bfseries Dr Raj Kadiwar\par}
\end{center}
\begin{abstract}For arbitrary products of elliptic curves over finite fields we give an integral generation argument for geometric Tate classes in every codimension. At the characteristic prime we use the semilinear Frobenius equation over finite extensions. One finite list of divisor products works simultaneously at all coefficient primes. Over a prescribed field we identify the obstruction with the corresponding primary part of one finite group of numerical classes. Transfer alone kills this group by 24. Additional descent arguments give the uniform annihilator six. General surjectivity over the prescribed field at 2 and 3 is left open.\end{abstract}
\section*{1. Statements}

Let \(k=\mathbf F_q\), \(q=p^f\), \(k_d=\mathbf F_{q^d}\), \(\bar k=\overline{\mathbf F}_p\), \(G_d=\operatorname{Gal}(\bar k/k_d)\). Take \(X=\prod_{i=1}^n E_i\), where each elliptic factor is defined over \(k\). Denote its base changes by \(X_d,\bar X\). For \(0\le r\le n\), put

\dispeq{T_\ell^r(d)=H^{2r}_{\rm et}(\bar X,\mathbf Z_\ell(r))^{G_d}\quad(\ell\ne p),
 \qquad
 T_p^r(d)=\{z\in H^{2r}_{\rm crys}(X_d/W(k_d)):\Phi z=p^r z\}.}{}

Here \(\Phi\) is the absolute semilinear crystalline Frobenius. Use the cycle maps of \href{https://arxiv.org/pdf/2507.09821\#page=2}{Scavia--Suzuki, (1.1)--(1.2)}. All the target groups embed in the corresponding geometric cohomologies. Set \(A_v^r=\bigcup_d T_v^r(d)\), taking the directed union over divisibility. Let \(N^r\) be integer cycles modulo geometric numerical equivalence on \(\bar X\), with its Galois action. Write \(M\) for the order of the action of Frobenius on \(\bigoplus_{i,j}\operatorname{Hom}_{\bar k}(E_j,E_i)\), with order 1 in the trivial case.

\textbf{Theorem 1.} There is a finite list of integral products of divisors over \(k_M\) generating \(N^r\). The cycle maps give isomorphisms

\dispeq{N^r\otimes\mathbf Z_v\simeq A_v^r \qquad\text{for every prime }v.}{}

In particular \(N^r\) is free of finite rank. For \(v=p\), these assertions concern only the finite-descent part of the semilinear eigenspace on \(\bar X\).

\textbf{Theorem 2.} Define

\dispeq{\Delta_r(d)=
 (N^r)^{G_d}/\operatorname{im}(\mathrm{CH}^r(X_d)\longrightarrow N^r).}{}

This group is finite, and

\dispeq{M\mid24,\qquad \frac{M}{\gcd(M,d)}\Delta_r(d)=0,\qquad
 \operatorname{coker}\big(\mathrm{CH}^r(X_d)\otimes\mathbf Z_v\to T_v^r(d)\big)
 \simeq\Delta_r(d)\otimes\mathbf Z_v.}{}

Thus the prescribed-field cycle maps are surjective in every degree at \(v\ge5\), including \(v=p\) when \(p\ge5\). They are surjective at every prime for \(r=0,1,n-1,n\). The assertions include products with repeated, isogenous or nonisomorphic factors and arbitrary elliptic endomorphism orders.

The rational calculation goes back to M. Spie\ss{}, Math. Ann. 314 (1999), 285--290, discussed by \href{https://arxiv.org/abs/1101.1730}{Kahn}. At the integral level \href{https://arxiv.org/abs/2507.09821}{Scavia--Suzuki} treat divisors and one-cycles on products of Jacobians. The unequal-order local argument in \S{}2 already occurs over the original coefficient ring in \href{https://github.com/tavisrudd/elliptic-integral-hodge/blob/v0.1.0/sections/05-all-degrees.tex\#L53-L132}{T. Rudd, tagged \S{}5.2}, up to a triangular change of the two pair generators. \href{https://zenodo.org/records/25227105}{L. Geiger, Theorem A, pp. 2--4} treats different CM fields and orders together, with the same suffix matching mechanism. \href{https://hexagonmath.org/pdf/2610.00662v1\#page=6}{Hippel\"{a}inen, Lemma 2.1} supplies the superspecial lattice calculation in every degree by the short specialization in \S{}4, beyond the \href{https://hexagonmath.org/pdf/2610.00662v1\#page=22}{fourfold computation in Table 1}. \href{https://zenodo.org/records/21778251}{Z. Liu} treats powers. We include proofs of the local saturation and crystalline tensor steps to specify exactly where divisibility enters. We have not established priority for the conclusions.

S. Pineda Montoya, \href{https://hexagonmath.org/pdf/2612.13603v1}{Integral Tate classes on supersingular abelian varieties via Artin--Schreier covers} (Hexagon 2612.13603v1), proves integral generation by opposite pairs for a lattice with two weights in \href{https://hexagonmath.org/pdf/2612.13603v1\#page=36}{Theorem 11.2}. His Theorem J gives surjectivity in every codimension on products of supersingular elliptic curves at each invertible prime, including over fields of characteristic two. The coefficient equal to the characteristic is outside that statement.

\section*{2. A matching lemma for arbitrary orders}

Let \(R=\mathbf Z_\ell\), \(F=\mathbf Q_\ell\), and \(K\) be a quadratic \'{e}tale \(F\)-algebra. A tensor of \(2h\) copies of the regular representation is called balanced if, over a splitting field, all its coordinates outside the words with \(h\) copies of each embedding are zero. For arbitrary full lattices \(L_i\subset K\), the balanced intersection in \(\bigotimes_R L_i\) is generated over \(R\) by products over perfect matchings of the two-slot balanced intersections.

To prove this, rescale each lattice by an element of \(K^\times\). This preserves the word spaces. In the field case divide by an element of minimal valuation. In the split case first normalize both projections to \(R\). Some element projects to units on both sides, since two proper subspaces do not cover a vector space, even over \(\mathbf F_2\). Divide by that element. We now have \(1\in L_i\subset\mathcal O_K\). Choosing a basis \(1,\theta\) of \(\mathcal O_K\) gives, after permutation,

\dispeq{L_i=Rx_i+Ry_i,\quad x_i=1,\quad y_i=\ell^{a_i}\theta,\quad
 0\le a_1\le\cdots\le a_{2h},\quad \theta^2=T\theta-N.}{}

The formula follows by projection modulo \(R\). For \(i<j\) set

\dispeq{A_{ij}=x_i y_j-\ell^{a_j-a_i}y_i x_j,\qquad
 D_{ij}=y_i y_j-T\ell^{a_j}y_i x_j+N\ell^{a_i+a_j}x_ix_j .}{}

They vanish on both equal-embedding coordinates by the quadratic equation. Their coordinates at \(x_i y_j,y_i y_j\) form the identity, so they generate the primitive two-slot lattice by dimension.

Mark the positions of \(x\) in any word having at most half its letters marked in every suffix. Pair each mark to an unused later unmarked position, moving from right to left. Use \(A\) on these pairs and \(D\) on any pairing of the remaining positions. The specified word has coefficient 1. Every other term strictly increases the sum of the indices of the marked positions. Indeed an alternate \(A\) term moves a mark to the right and either alternate \(D\) term adds marks. Thus the columns have a unit triangular minor. The number of words with \(j\) marks is
\(\binom{2h}j-\binom{2h}{j-1}\) for \(0\le j\le h\), by reversal and reflection up to the first excess of marks. The sum is \(\binom{2h}h\), the rational rank. The constructed primitive submodule is therefore the entire intersection. This proof works unchanged over any discrete valuation ring of a nonarchimedean local field of characteristic zero.

\section*{3. The geometric degrees and the available pairs}

We use the standard exterior algebra and K\"{u}nneth descriptions of integral cohomology of abelian varieties. For the crystalline algebra see \href{https://arxiv.org/pdf/2507.09821\#page=7}{Scavia--Suzuki, Lemma 2.4}. For the prime-to-characteristic statement one may also lift each elliptic equation to a smooth proper model, use smooth proper base change at finite levels and compare to complex tori. All groups used here are free, with base change on the crystalline side to the Witt ring of an algebraic extension. For the two-slot classes we import the integral divisor theorem over finite fields, \href{https://arxiv.org/pdf/2507.09821\#page=8}{Scavia--Suzuki, Theorem 2.5, (2.8)--(2.9)}. Apply it over every finite extension.

For a pair the N\'{e}ron--Severi group is generated by origins in the two axes and the mixed classes attached to a basis of geometric Hom. Indeed subtract the restrictions to the two axes from a line bundle. With the resulting rigidifications it is the pullback of the Poincar\'{e} bundle by a morphism from the second curve to the dual of the first taking zero to zero. Such morphisms are homomorphisms. Conversely each gives the required bundle. We use the principal polarizations and the usual sign convention in which the mixed class associated to \(a:E_j\to E_i\) is

\dispeq{(q_i+a q_j)^*[0_i]-q_i^*[0_i]-(\deg a)q_j^*[0_j],}{}

in cohomology, with \(q_i,q_j\) the projections and \(\deg 0=0\). The actual rigidification subtracts \(q_j^*a^*[0_i]\). Its numerical and cohomological classes give the same expression. This construction is Galois equivariant. The axis and mixed descriptions follow also by expanding the alternating degree-two class of the origin under addition. In particular no factor of two enters. The integral divisor theorem gives precisely the integral mixed two-slot target after projection. A single basis of each Hom and the origins suffices at all primes. Hom is finite free by the elliptic endomorphism classification and composition with a dual isogeny.

Suppress slots of degree zero and two in a K\"{u}nneth component, supplying units and origin classes there. Among the degree-one slots, separate the supersingular factors and the ordinary geometric isogeny classes. The latter have distinct imaginary quadratic endomorphism fields \(K_j\) in which \(p\) splits. Indeed for two ordinary elliptic curves with the same field over a common finite extension, conjugate one eigenvalue if needed so the prime over \(p\) with positive valuation agrees. The ideals of these Frobenius numbers agree, so their quotient is an imaginary quadratic unit and hence a root of unity. A common power now gives isogeny by \href{https://www.jmilne.org/math/CourseNotes/AV.pdf\#page=85}{Honda--Tate, Milne, II Theorem 2.1}. The converse is by transport.

After a finite extension all Hom bases are defined and supersingular Frobenius is positive scalar \(\sqrt Q\), where \(Q\) is the enlarged field size. For the latter fact, an endomorphism commuting with a full quaternion order is rational scalar, and squaring removes any sign. In each ordinary class the Frobenius roots are \(\pi_j,\bar\pi_j\). The vectors of valuations above \(p\) of \(\pi_j/\bar\pi_j\) in a common Galois field are nonzero eigenvectors for distinct quadratic characters. They are linearly independent over \(\mathbf Q\). Thus a word in degree \(2r\) has Frobenius eigenvalue \(Q^r\) up to a root of unity exactly when it is balanced in each ordinary class. To see necessity square the eigenvalue ratio and take valuations. For sufficiency pair opposite ordinary letters and count the remaining supersingular slots. The operators are semisimple here by the displayed scalar and quadratic descriptions. This also gives the rank in a nonzero block with \(2s\) supersingular and \(2h_j\) ordinary slots of class \(j\),

\dispeq{2^{2s}\prod_j \binom{2h_j}{h_j}.}{}

An odd number in any class gives zero.

For \(\ell\ne p\), each ordinary degree-one space is the regular module over \(K_j\otimes\mathbf Q_\ell\), since both distinct embeddings occur once. The lattices in one class need not be equal. The intersection lattice of the product of the indicated rational subspaces is the tensor product of their intersections, by splitting each primitive submodule over a DVR. Apply \S{}2 on every ordinary block. On supersingular pairs all tensors are permitted and available by the divisor theorem. Pair arbitrarily in that block. This proves generation away from \(p\).

\section*{4. Crystalline generation including characteristic two}

Let \(W=W(\bar k)\) with Witt Frobenius \(\sigma\). On the geometric cohomology write \(P_q\) for the linear pullback of the base-changed \(q\)-power Frobenius endomorphism of the model. In coordinates over \(W(k)\) put \(\tau=1\otimes\sigma^f\). Then \(\Phi^f=P_q\tau=\tau P_q\). For \(\Phi z=p^r z\), the condition \(P_q^d z=q^{rd}z\) is equivalent to \(\tau^d z=z\) since \(P_q\) is injective. This proves the finite-descent description and \(T_p^r(d)=(A_p^r)^{G_d}\). The linear condition permits exactly the word spaces of \S{}3, by using the enlarged model there.

Ordinary Frobenius roots are a unit and a nonunit in \(\mathbf Z_p\). Their unit difference splits the two lines integrally, including on nonisomorphic factors. The lines are stable for \(\Phi\), of slopes 0 and 1. On generators its coefficients are respectively a unit and \(p\) times a unit. Normalize them to \(1,p\) by solving \(\sigma(u)/u=c\) for units \(c\) of \(W\). Solve first modulo \(p\), then correct one digit at a time by surjectivity of \(x\mapsto x^p-x\) on \(\bar k\). Every balanced ordinary word is now a product of opposite pairs, each solving the equation in its Tate degree. By \S{}3 all these pairs are available. Cancelling their multipliers and the multipliers of origins is valid by freeness.

For each supersingular degree-one module \(M\) choose \(a,b\) with

\dispeq{\Phi a=b,\qquad \Phi b=-p a .}{}

Here is one construction. The determinant valuation is one and \(\Phi\bmod p\) is nilpotent of rank one, the nilpotence following also from a scalar power of model Frobenius of positive valuation. Thus \(\Phi^2 M\subset pM\) with equality by determinant. The invertible \(\sigma^2\)-semilinear map \(-\Phi^2/p\) has a fixed basis over \(W\) in the sense that it fixes the basis vectors. Modulo \(p\) this follows from Lang's theorem for \(\mathrm{GL}_2\), then lift via the entrywise surjectivity of \(x\mapsto x^{p^2}-x\). Take a fixed vector \(a\) outside the kernel of \(\Phi\bmod p\). The vectors \(a,b=\Phi a\) are a basis by nilpotence and have the desired equations.

In the notation of Hippel\"{a}inen's lemma the permutation exchanges the two letters in each slot. The cost of an integral word after extension of scalars to \(W\) is \(\max(0,s-h)\) for \(2s\) slots with \(h\) letters \(b\), using the opposite word for the inverse step. Pair unlike letters first and pair the equal leftovers. This achieves exactly that cost as a sum of pair costs. We include the descent on the two coefficients explicitly.

In \(2s>0\) supersingular slots let \(w'\) denote the complement of the word \(w\) in these letters. If \(w\) has \(h\) letters \(b\), the equation on the two coefficients is

\dispeq{c_{w'}=(-1)^h p^{h-s}\sigma(c_w),\qquad \sigma^2(c_w)=c_w .}{}

Choose \(h\ge s\) in each pair. Thus \(c_w\) is arbitrary in \(W_2=W(\mathbf F_{p^2})\). For \(s=1\) the entire lattice of such solutions is already supplied by \S{}3.

Match every \(a\) in \(w\) with a \(b\), then pair the remaining \(b\)'s with one another. For each matched subword \(w_j\) with \(h_j\) letters \(b\) take the two-slot tensor

\dispeq{z_j w_j+(-1)^{h_j}p^{h_j-1}\sigma(z_j)w'_j,\qquad z_j\in W_2 .}{}

Extend their product multilinearly from \(W_2^{\otimes_{\mathbf Z_p}s}\). This ring is a product of \(2^{s-1}\) copies of \(W_2\), indexed by conjugating subsets of the last \(s-1\) entries and multiplying. This is finite \'{e}tale splitting, valid also at 2, as a generator's two conjugates differ by a unit. Choose the entry at the all-unconjugated projection to be \(c_w\), all others zero. In the resulting sum of products every partly flipped word disappears. The two remaining coefficients are exactly those required since \(\sum(h_j-1)=h-s\). For zero supersingular slots the coefficient equation just gives \(\mathbf Z_p\). This proves generation in the stated crystalline target.

\section*{5. A single lattice of numerical classes}

Let \(D\) be the integral span of the listed products modulo numerical equivalence. It has finite rank and no torsion, since numerical classes are detected by integer-valued intersections. On complementary K\"{u}nneth blocks the rational pairing on permitted words is perfect. The ordinary letters pair with their opposites and the supersingular tensors are unrestricted over a splitting field. At \(p\) the solutions of \S{}4 span the whole permitted word space over the fraction field of \(W\), since \(W_2\) splits \'{e}tale after scalar extension and the nonzero powers of \(p\) become invertible. Hence the restricted pairing over \(\mathbf Q_p\) is nondegenerate too. With the trace normalization the pairing on fixed tensors takes values in \(\mathbf Q_p\).

Cycle classes over finite extensions belong to the specified targets. Their cup products with complementary cycles have traces given by intersection numbers. Indeed one may check this after geometric base change. In top degree every closed point there is a product of curve points, each of the same class as the origin. Classes respect products and the trace of the product of origins is one. Thus numerical triviality implies cohomological vanishing by the spanning and nondegeneracy just proved, and the converse holds by the same intersection formula. Choose a \(\mathbf Z\)-basis of \(D\). By nondegeneracy and the complementary spanning assertion we can select complementary products with invertible rational intersection matrix. The same matrix remains invertible over every \(\mathbf Q_v\). It follows that \(D\otimes\mathbf Z_v\to A_v^r\) is injective, and it is surjective by \S{}\S{}3--4. For any integral cycle solve for its coordinates by pairing with those complementary products. The coordinates are rational and are integral at every prime in a \(\mathbf Z\)-basis of \(D\). They are therefore integers. This proves \(N^r=D\) and Theorem 1.

\section*{6. Descent and residual cases}

For \(\ell\ne p\), Pineda Montoya, \href{https://hexagonmath.org/pdf/2612.13603v1\#page=37}{Corollary 11.3}, gives the uniform multiplier \(12\) for the integral cokernel on products of elliptic curves. His \href{https://hexagonmath.org/pdf/2612.13603v1\#page=42}{Corollary 12.6} shows that another annihilator is the least common multiple of the orders of the consistently oriented ordinary Frobenius ratios within their quadratic fields. The empty least common multiple is one. In particular the invertible-coefficient assertion at \(\ell\ge5\) already follows there. Here the transfer calculation acts on one numerical quotient and includes the characteristic prime.

The period and transfer mechanism also appears in \href{https://zenodo.org/records/25654161}{E. Ercan, \S{}7}, including the prime-primary subextension argument.

Theorem 1 is equivariant. Taking the kernel of a single Frobenius difference commutes with tensoring by \(\mathbf Z_v\) by flatness. This proves the asserted cokernel identification. All products used in Theorem 1 are defined over \(k_M\). For a class fixed over \(k_d\), lift it to a combination of those products over \(k_{\operatorname{lcm}(M,d)}\). Transfer to \(k_d\). After geometric restriction the transferred class is the sum of its conjugates, hence \((M/\gcd(M,d))\) times the desired class. This is the usual finite \'{e}tale \href{https://stacks.math.columbia.edu/tag/02RF}{base change for cycles}. For \(r=0,1,n-1,n\) each block contains at most two degree-one slots. Its mixed invariants come from Hom over the prescribed field, giving surjectivity without transfer.

On ordinary Hom the order divides 12 by the possible roots of unity of imaginary quadratic fields. In the supersingular case a scalar power gives that \(\zeta=\pi^2/q\) is a root of unity in an algebra of degree at most two. Hence \(\zeta^{12}=1\) and every \(\pi^{24}=q^{12}\). Frobenius acts on Hom by \(a\mapsto\pi_i a\pi_j^{-1}\) in rational coordinates, which proves \(M\mid24\). In fact \((\operatorname{tr}\pi)^2/q=2+\zeta+\zeta^{-1}\) gives \(4,0,1,2,3\) for orders \(1,2,3,4,6\). When \(p=2\) and \(f\) is odd a common scalar occurs at exponent 8, and when \(p=3\) and \(f\) is odd at exponent 6. Ordinary ratios in those two characteristics have order at most two, since \(p\) must split. In all other cases exponent 12 suffices. This proves Theorem 2.

\section*{7. A uniform annihilator}

\textbf{Theorem 3.} For every product, codimension and field extension as in Theorem 2, \(6\Delta_r(d)=0\).

The 3-primary part is killed by three by Theorem 2, which also excludes other primes apart from two. It remains to represent twice every prescribed class at coefficient two. Replace the base by any prescribed extension at the outset. Section 8 handles odd characteristic, using the integral calculation below. Section 9 handles characteristic two directly. The argument does not assume that every invariant Chow class descends.

\subsection*{7.1. Two twisting graphs in odd characteristic}

Let \(k\) be any finite field of odd characteristic, \(l=k(\sqrt\delta)\) its quadratic extension and \(\sigma\) the nonidentity element of \(\operatorname{Gal}(l/k)\). For an elliptic curve \(E/k\) write \(E^-\) for the negation twist and \(u:E^-_l\to E_l\) for the untwisting with \(\sigma u=-u\). On \(Y=E\times E^-\) use

\dispeq{D=\Gamma_u-\{0\}\times E^- - E\times\{0\},\qquad
 a=x(P)-x(uQ)}{}

with \(x\) the coordinate of the quotient by negation with double pole at the origin. We view maps from the second curve to the first as graphs in that order. Thus \(D+\sigma D=\operatorname{div}(a)\).

\textbf{Lemma.} For any two such elliptic curves the product \([D_1]\boxtimes[D_2]\) over \(l\) is the restriction of an integral Chow class over \(k\).

\subsection*{7.2. Moving prescribed fibres}

Let \(C/k\) be an elliptic curve over a finite field of size \(q>9\) and \(S\) a finite set of closed points on \(C\). There is an effective correspondence with components

\dispeq{C\xleftarrow{p_j} M_j \xrightarrow{r_j} C,\qquad m_j>0}{}

where the \(M_j\) are smooth projective integral curves over \(k\), not necessarily geometrically connected, and both arrows are finite flat. It satisfies

\dispeq{\sum_j m_j r_{j*} p_j^* = 1\quad\text{on }J_C=C,}{(1)}

and \textbf{every point of every \(p_j^{-1}S\) has even degree over \(k\)}.

On \(C\times C\) start with \(\mathcal O(\Delta)\otimes\operatorname{pr}_2^*\mathcal O_C([0])\). Its restriction over \(d\) on the first factor has class \([d]+[0]\). If \(d\in S\) has odd degree, choose \(R\) in the quadratic extension of \(k(d)\) with \(R\notin C(k(d))\) and \(R+F_d R=d\), where \(F_d\) is \(|k(d)|\)-power Frobenius. Indeed \(1+F_d\) is a separable isogeny. Its kernel has size \(|k(d)|+1+\operatorname{Tr}(F_d)\ge(\sqrt{|k(d)|}-1)^2\), the order of the twisted curve. This bound exceeds four. Every preimage is fixed by \(F_d^2\), and at most four are rational over \(k(d)\). Prescribe a section cutting out the conjugate pair on this fibre.

The pushforward by \(\operatorname{pr}_1\) is locally free and commutes with base change by vanishing of \(H^1\) on the degree-two fibres. Twist by a sufficiently positive line bundle on the first curve so all the prescribed nonzero sections lift simultaneously, by vanishing after subtracting the specified points. Choose a nonzero section. Normalize the components of its divisor, keeping multiplicities and discarding components constant under either projection. These discarded components act trivially on Jacobians, as do pullbacks from either factor. The diagonal gives (1). The residue field above each prescribed \(d\) contains the indicated quadratic field, also on the normalizations. Above even-degree points this conclusion about parity is automatic.

In particular a function on \(C\) with divisor supported on \(S\) pulls back to a norm on each \(M_j\). Indeed all valuations at points of odd degree vanish, and at points of even degree \(\delta\) is square in the residue field. Thus the quaternion class of the function and \(\delta\) is unramified, and the Brauer group of a smooth projective curve over a finite field is zero. This applies over the full finite constant field of \(M_j\). If it already contains \(l\) the norm is from the split algebra.

\subsection*{7.3. A pencil on each pair}

We may make an odd extension of \(k\) with \(q>9\) and \(T\in E(k)[2]\) nonzero. Indeed Frobenius permutes the three nonzero points and its cube fixes at least one. The quadratic twist remains nonsplit as a twisting datum. We use a common such extension for the two pairs, and return to the original field at the end.

Take the degree-two quotient

\dispeq{h:E\longrightarrow\mathbf P^1,\qquad P\longmapsto h(P)}{}

for the involution \(P\mapsto T-P\). Concretely use the linear system \(|[0]+[T]|\). Translation by \(T\) induces an involution on this line with two rational fixed values. Their fibres are \(\{0,T\}\) and the complementary pair in \(E[2]\), since \(S+(S+T)=T\) for \(S\in E[2]\). The pairs are stable over \(k\). The induced map is nontrivial, as translation is not the deck involution. Normalize these values to zero and infinity. Thus

\dispeq{h(P+T)=-h(P).}{}

Choose \(R\in E(l)\) with \(R+\sigma R=T\) by the same separable isogeny \(1+\operatorname{Frob}_q\) as above. Put

\dispeq{\alpha(Q)=R+uQ,\qquad h'(Q)=h(\alpha(Q)),\qquad
 t=h(P)/h'(Q)\in k(Y)^\times .}{}

Indeed \(\sigma\alpha=T-\alpha\), so \(h'\) descends. On \(Y_l\) we have

\dispeq{\operatorname{div}\frac{t-1}{t+1}
    =(1+\sigma)(\Gamma_\alpha-\Gamma_{T+\alpha}),}{(2)}

\dispeq{\operatorname{div}(t-1)
    =(1+\sigma)\Gamma_\alpha -
       \operatorname{pr}_1^*(h)_\infty-\operatorname{pr}_2^*(h')_0 .}{(3)}

For (3) use the equation of the diagonal in two copies of the projective line, then subtract the pole divisor of the numerator coordinate and the zero divisor of the denominator coordinate. For \(t+1\) replace \(\alpha\) by \(T+\alpha\). The two graphs in each numerator are distinct at the generic point, of multiplicity one.

The ratio in (2) is a norm. The half on the right has degree zero on both factors. Its mixed component in \(\operatorname{Hom}(E^-_l,E_l)\) is \(u-u=0\), since translation does not change the map on Jacobians. Its class in \(\operatorname{Pic}^0(Y_l)\) therefore has norm zero. For any such class \(c\), write \(c=(1-\operatorname{Frob}_q)d\) on the dual abelian variety over \(\bar k\), possible since the map is an isogeny. Then \(d\) is fixed by \(\operatorname{Frob}_q^2\), so it comes from a divisor over \(l\) by the rational origin. Subtract its difference with its conjugate from the half to obtain a principal divisor. The norm of the function giving this principal divisor agrees with the ratio up to a constant, which is a norm. We use this argument again below.

Apply \S{}7.2 on each of the two curves making up a pair, prescribing the zero and pole sets of \(h,h'\) respectively. Write \(p=p_j\times p'_i,\ r=r_j\times r'_i,\ m=m_jm'_i\) on the product of normalizations. Work on all components of these smooth surfaces. On each, \(p^*t\) is a norm, and \(p^*(t-1)\) and \(p^*(t+1)\) have the same norm class by (2). Further

\dispeq{L_{ji}=p^*\Gamma_\alpha-\text{one half of the pulled-back axes in (3)}}{}

satisfies \(L_{ji}+\sigma L_{ji}=\operatorname{div}(p^*(t-1))\). Indeed each point over the specified sets splits into a conjugate pair after the quadratic extension. Take \(L_E=\sum m r_*L_{ji}\). Its sum with its conjugate is principal by the divisor formula for field norms.

In (4) we record the action of a correspondence on Jacobians from the second curve to the first. The graph of \(u\) acts by \(u\). In the addition coordinates of \S{}3 its mixed class has parameter \(-u\), since the graph is cut out by \(P-uQ=0\). We use the same convention for both halves \(L_E\) and \(D\). The mixed action of \(L_E\) is

\dispeq{\Big(\sum_jm_jr_{j*}p_j^*\Big)u
                \Big(\sum_i m'_i p'_{i*}(r'_i)^*\Big)=u.}{(4)}

The axes have zero mixed part. Pulling back a graph pushes down on the second side and pulls back on the first in its action on degree-zero classes. Pushforward reverses these operations. The second sum is the transpose of (1) for the Jacobian polarizations. The computation includes all components and inseparable degrees. Both \(L_E,D\) have degree zero in each variable since their sums with their conjugates are principal. Thus \(L_E-D\) is in \(\operatorname{Pic}^0(Y_l)\) and has norm zero, hence equals \((1-\sigma)d_E\) in the Picard group by \S{}7.3.

\subsection*{7.4. Changing one marked value}

We use an interpolation lemma over the constants. Give two lists of four distinct rational points of the projective line. After some odd extension of \(k\), there is a degree-three rational map taking the first list to the second in order, such that the residual divisor in each of the four fibres is a single closed point of degree two.

Indeed write \(u_i,v_i\) for the two lists. Consider pairs \((P,Q)\) of binary cubics with the four linear constraints that \((P(u_i),Q(u_i))\) be proportional to \(v_i\), allowing zero for now. Their solution space \(V\) has dimension four. Evaluation at the four points identifies \(V\) with the direct sum of the four target lines, after fixing representatives. For each \(i\) apply a nonzero linear functional killing \(v_i\) to \((P,Q)\), and divide by the linear form vanishing at \(u_i\). This gives a linear map \(V\to\operatorname{Sym}^2(k^2)^*\) onto the binary quadratics. Indeed its values at the other three points are independently prescribed, since the target points are distinct. Its kernel is precisely the \(i\)-th coordinate axis.

The four discriminants on \(V\) are rank-three quadratic forms. Each is geometrically irreducible, since a product of two linear forms has rank at most two in odd characteristic. They are pairwise nonproportional since the radical lines differ. On a general affine line they consequently give degree-two polynomials with simple, pairwise disjoint roots. For detail, a general direction avoids all four quadrics. For each form a general parallel line then cuts two distinct points, by completing a square and choosing the component perpendicular to the direction to have nonzero value. The pairwise intersections have dimension at most two and their images in the three-dimensional space of parallel lines are not dense. Also require that the chosen line is not contained in any of the four coordinate hyperplanes. These are finitely many open conditions over \(k\). A fixed nonempty open of affine space defined over \(k\) has points over every sufficiently large finite extension, by the polynomial root bound. Thus choose such a line over a large odd extension with \(q'\) elements.

On this line there are \(q'/16+O(\sqrt {q'})\) arguments with all four discriminants nonsquare. Indeed expand the product of \(1-\chi\) applied to the four polynomials and divide by 16, discarding at most eight roots. Every nonempty product is squarefree of degree at most eight, so the \href{https://page.mi.fu-berlin.de/szabo/PDF/SubgraphsPNG.pdf\#page=35}{multiplicative Weil bound} gives the stated uniform error, factoring out leading coefficients. We may also discard the four coordinate hyperplanes. The resulting \(P,Q\) have no common zero. All four marked values are defined. A common zero elsewhere would have to be a common root of four irreducible quadratics. If all four had this same degree-two factor, the residual map after cancelling would be linear. To rule this out directly in the application, take the lists \(0,\infty,1,s\) and \(0,\infty,1,t\) with \(s\ne t\), for which such a linear map cannot exist. For the general interpolation lemma one can also exclude the resultant locus before counting. It is proper since, if there is a linear identification of the two lists, the bad pairs outside the four coordinate hyperplanes are multiples of that unique linear pair by one binary quadratic, a subspace of dimension three. Require the affine line not to be contained in this subspace and omit its possible intersection. This proves the lemma.

Apply the lemma to those two lists for \(s\ne t\) and write the rational function as \(f=P/Q\) in an affine coordinate \(T\). Up to constant factors, each of

\dispeq{\frac{f(T)}{T},\qquad \frac{f(T)-1}{T-1},\qquad
         \frac{f(T)-t}{T-s}}{}

is a quotient of two irreducible quadratics over the enlarged constant field, since the prescribed pole is infinity. Hence each is a norm for the constant quadratic extension.

Use this with \(s=-1,t=2\) on the second pair, taking the identity in characteristic three since the parameters coincide. The norm identities persist on every component after the common odd extension. Thus for the two pencils we have parameters \(-1\) and \(2\), respectively.

\subsection*{7.5. Descent by tame symbols}

Work on the product \(X\) of two of the surfaces just constructed, one for each elliptic pair. Write \(t_i\) for the two pencils of \S{}7.3 and \(p\) for the respective covering maps. On the two surfaces write \(\widetilde D_i\) for the chosen halves \(L_{ji}\), so \((1+\sigma)\widetilde D_i=\operatorname{div}(a_i)\) with \(a_i=p^*(t_i-1)\). Reserve \(D_i\) for the normalized graphs of \S{}7.1. Use the argument componentwise, allowing function rings which are products of fields. A split pair of components interchanged by the quadratic automorphism uses the two-element orbit calculation.

Here and below, functions and divisors from either pair are pulled back to \(X\). Put \(K=k(X)\), \(L=l(X)\), and use additive notation on

\dispeq{M=\bigoplus_{P\in X_l^{(1)}}\kappa(P)^\times,\qquad
   B=\ker\big(\partial:M\longrightarrow Z^2(X_l)\big)}{}

where \(\partial\) sums the principal cycles on the prime divisors. For \(f,g\in L^\times\) use the tame symbol with component

\dispeq{T_P(f,g)=(-1)^{mn}(g^m/f^n)|_P,\qquad m=v_P(f),\ n=v_P(g).}{}

This lies in \(B\). For an elementary verification take a codimension-two local ring. It is regular, hence factorial. By bilinearity reduce to units and prime elements. A unit restricts to a unit, equal primes give a sign, and two different primes give opposite contributions, both computed by the length of the quotient by the two primes. This proof uses the length definition of the divisor even on a singular prime. The formula is skew in its entries. For \(f,1-f\in L^\times\) we have \(T(f,1-f)=0\) in additive notation, by testing positive, negative and zero valuations (at a pole \((1-f)/f\) has residue \(-1\)).

For \(f,g\in K^\times\) write \([f,g]\) for its class in \(B^\sigma/(1+\sigma)B\). This is bilinear with exponent two. It kills norms in either entry by equivariance of \(T\) on \(L\), including every nonzero finite-field constant. Also \([f,f]=[f,-1]=0\), so the bracket is alternating and symmetric. For the next identity require \(f\), \(g\) and \(f-g\) to be units in the product of function fields, that is, nonzero in every component. Steinberg applied to \(f/g\) then gives

\dispeq{[f,g]=[f-g,fg].}{(5)}

We show that \([a_1,a_2]=0\) suffices for descent of \(\widetilde D_1\widetilde D_2\).

Choose \(h_0\in B\) with \(T(a_1,a_2)=(1+\sigma)h_0\). Define \(\alpha\in M\) by putting \(a_2\) on the components of \(\widetilde D_1\) with their multiplicities, and \(a_1\) on the components of \(-\widetilde D_2\) with theirs. These divisors on separate pairs meet properly. Then

\dispeq{(1+\sigma)\alpha=T(a_1,a_2),\qquad
 \partial\alpha=\widetilde D_1\,\sigma \widetilde D_2-\sigma \widetilde D_1\,\widetilde D_2.}{}

Hence \(\alpha-h_0=(1-\sigma)h\) for some \(h\in M\). Indeed on two-element orbits use either component, and on fixed primes the residue field has the nontrivial involution on constants. If \(u\sigma u=1\), take \(v=1+u\) for \(u\ne-1\), or a nonzero trace-zero constant for \(u=-1\), to get \(u=v/\sigma v\). Only finitely many components are needed. Consequently

\dispeq{-\widetilde D_1\,\sigma \widetilde D_2+\partial h}{(6)}

is invariant as an actual integral cycle. It descends since the extension is separable and components of the base change of any prime form a single orbit with multiplicity one. Its Chow class is \(\widetilde D_1\widetilde D_2\) since \(\sigma \widetilde D_2+\widetilde D_2\) is principal.

For the norm classes put \(t=-1\), \(x=p^*t_1\) and \(y=f(p^*t_2)\), with \(f\) as in \S{}7.4, the identity in characteristic three. Interpolation changes only the test function on the second pair. The descent above uses the original \(a_2=p^*(t_2-1)\) and the same half-divisor \(\widetilde D_2\). Write \(\langle u\rangle\) for the class in \(K^\times/N_{L/K}L^\times\), additively. By \S{}7.3 we have

\dispeq{\langle x\rangle=0,\qquad
       \langle x-1\rangle=\langle x-t\rangle=\langle a_1\rangle .}{}

The norm ratios of \S{}7.4 give the same identities for \(y\), with \(1-t=2\) in place of \(t\) and \(a_2\) in place of \(a_1\). Put \(z=1-y\). The classes of the following pairs at \(b=0,1,t\) are

\dispeq{\begin{array}{c|ccc}
 b&0&1&t\\ \hline
 \langle x-b\rangle&0&\langle a_1\rangle&\langle a_1\rangle\\
 \langle z-b\rangle&\langle a_2\rangle&0&\langle a_2\rangle .
 \end{array}}{}

On every geometric component the two nonconstant functions \(x,z\) come from separate factors and are algebraically independent. Thus \(x-z\) is nonzero on each component, as are \(x-b\) and \(z-b\) for \(b=0,1,t\). Apply (5) to each column and sum. The left side is \([a_1,a_2]\). The right side vanishes because the common first entry is \(x-z\) and each class occurs twice in the second entry. It is essential here that the two partitions of the four marked values, including infinity, differ.

Push these cycles along the two maps \(r\) and take the indicated integral linear combinations. The restriction of the resulting class over the quadratic field is the product of the two summed halves. Each summed half \(L_i\) satisfies (4), has principal sum with its conjugate and differs from \(D_i\) in the Picard group by \((1-\sigma)d_i\), by \S{}7.3. The replacement of \(L_1\) by \(D_1\) changes the product by

\dispeq{((1-\sigma)d_1)\boxtimes L_2=(1+\sigma)(d_1\boxtimes L_2)}{}

in Chow, a class descending by transfer. The same holds for the second replacement. Finally push the descended cycle down the odd extension of degree \(n\). Its restriction to the original quadratic field represents \(n[D_1]\boxtimes[D_2]\). Transfer from the quadratic field itself gives twice the product, so subtraction yields the single product over the original field.

\section*{8. Odd characteristic at coefficient two}

Compare Pineda Montoya, \href{https://hexagonmath.org/pdf/2612.13603v1\#page=42}{Proposition 12.7}. For the products in that proposition, in odd characteristic with ordinary multiplier \(D\) satisfying \(4\nmid D\), his reduction tests the product of two degree-two classes of Frobenius sign \(-1\) after a specified odd extension. We restrict to actual products of elliptic curves. The preceding construction descends a product of two twisting graphs in integral Chow, and the argument below explains how it applies to the negative pairs in these products.

Call a product admissible if no two ordinary factors from one geometric isogeny class have a Frobenius ratio of order divisible by four, transporting to the same endomorphism field. This transport is independent of isogeny by commutativity. The ratios are roots of unity by \S{}6. For an admissible product we prove surjectivity at two. Write \(t_A:A^-\to A\) for the untwisting and \(U(A,B)\) for the assertion that the product of the two normalized twisting graphs is represented over the base. This is supplied by \S{}7.

In the integral K\"{u}nneth decomposition, Tate twists on pairs are understood, and origins and degree-zero slots can be suppressed. Let the geometric Tate lattice mean the union of invariants under open subgroups. By \S{}\S{}2--3 it splits as a tensor product of balanced ordinary blocks and a full tensor of an even number of supersingular slots, or is zero. These splittings use saturated submodules. We use the divisor comparison in \href{https://arxiv.org/pdf/2507.09821\#page=8}{Scavia--Suzuki, Theorem 2.5}.

If an integral mixed pair class changes sign under Frobenius, it comes from a \(\mathbf Z_2\)-combination of actual anti-invariant geometric homomorphisms. Indeed the correspondence \(h\mapsto D(h)\) is an equivariant isomorphism from geometric Hom completed at 2 to the mixed pair lattice, and taking the kernel of Frobenius plus one commutes with flat extension. Any such \(h:C\to A\) is \(t_A h_0\) for \(h_0:C\to A^-\) over the base, by Galois descent. Thus a product of two anti-invariant pairs is a linear combination of pullbacks of the tests \(U(A,B)\) along

\dispeq{(1,h_0,1,g_0):A\times C\times B\times D\to A\times A^-\times B\times B^- .}{}

The mixed pair formula is functorial with this normalization on \textbf{cohomology}. Pullback of a graph without its pure components would not have that property. All nonzero homomorphisms are finite flat isogenies, and the zero terms can be dropped. When the input product is admissible, its selected target factors \(A,B\) and their sign twists give an admissible fourfold. Changing a ratio by a sign never introduces order four.

More generally, if each factor in a generating product of pair classes has sign \(+1\) or \(-1\), and the full product is invariant, pair up the negative factors and apply the preceding argument. Positive pair classes are supplied over the base by the degree-two comparison. All products of the sign pairs just considered, whether or not the tests hold, are supplied over the quadratic extension. This observation concerns the span of invariant products. It does not replace invariants of a quotient by a quotient of invariants. We verify spanning below.

It suffices to work over the cubic extension. Indeed restriction followed by transfer is multiplication by three on invariant classes, a 2-adic unit. Write \(Q=q^3\) for its cardinality and \(F\) for a Frobenius generator acting on twisted cohomology. On ordinary pairs in one class the ratios are now signs. They are quotients of signs assigned to individual slots relative to a reference curve, by transport of their Frobenius endomorphisms. Thus on every permitted ordinary block \(F\) acts by a scalar sign, the product of all its slot signs, since the integral matching products generate. Each ordinary pair in such a product separately has a sign.

For a supersingular curve let \(P\) be its untwisted \(Q\)-Frobenius on the rank-two \(\mathbf Z_2\)-lattice. Before the cubic extension, the square of the Frobenius number divided by \(q\) is a root of unity of order \(1,2,3,4\) or \(6\). This follows by commuting a power with the quaternion endomorphism basis, as in \S{}6. Order four would require \(2q\) to be a square. After cubing, \(P^2=Q\) or \(-Q\). If \(P^2=Q\) then \(P\) is a scalar \(\pm\sqrt Q\) and \(Q\) is square. Indeed a nonscalar quadratic element with square \(Q\) would have norm \(-Q\), contradicting degree. Put \(2s\) for the number of supersingular slots. Their action is \((\bigotimes P_j)/Q^s\), with the whole block also multiplied by the ordinary sign. This is the geometric Frobenius convention. Inverting the operator gives identical invariant and sign tests.

\textbf{Square \(Q\).} Divide each \(P_j\) by \(\sqrt Q\), a 2-adic unit. Each resulting matrix is scalar \(\pm1\) or has square \(-1\). In the latter case its reduction cannot be scalar, because \((1+2B)^2\equiv 1\bmod4\). Call such a slot active. An odd active count makes \(F^2=-1\), so there are no fixed vectors in the free lattice. With zero active count every supersingular pair is a sign module, and any fixed full product has total positive sign. Use the sign argument above.

With positive even active count choose one active slot and \(e\) such that \(e,P_je\) is an integral basis. Such an \(e\) exists modulo 2 since a nonscalar operator on a two-dimensional space cannot preserve every line, and the basis lifts. The entire lattice is then \(W\oplus FW\), where \(W\) uses \(e\) in this slot and all other factors are unrestricted within their prescribed blocks. Since \(F^2=1\), every fixed class is \((1+F)w\) for some \(w\in W\). Over the quadratic extension the ordinary pairs all have positive sign. Pair the active supersingular slots among themselves, and the inactive ones among themselves. On each such pair the squared Frobenius after twist is the identity, so \textbf{every} pair tensor is a class of a divisor over that extension. Hence \(w\) is algebraic there and its transfer gives the required class. No division by 2 was used.

\textbf{Nonsquare \(Q\).} Every supersingular slot has \(P_j^2=-Q\). If any is nonscalar modulo 2, the same \(W\oplus FW\) argument works, pairing the supersingular positions arbitrarily over the quadratic extension. Otherwise every \(P_j\) is the identity modulo 2. On any pair the operator \(T=(P_j\otimes P_k)/Q\) has square 1 and is congruent to 1 modulo 2. Now \((1+T)/2\) and \((1-T)/2\) are integral complementary idempotents. Thus the entire supersingular tensor decomposes integrally into products of pair sign modules. The ordinary part has scalar sign on the block. The invariants consist exactly of the total-positive summands. Apply the sign argument above.

For an arbitrary product, squaring Frobenius reduces every ordinary ratio to order dividing six. Over the quadratic extension we now have surjectivity. Transfer gives twice the original invariant.

\section*{9. Characteristic two at coefficient two}

Let \(k=\mathbf F_q,\ q=2^f\), replacing the original field by any of its finite extensions at the outset. Write \(k_j/k\) for the degree-\(j\) extension. We prove

\dispeq{2\,T_2^r(1)\ \subseteq\
  \operatorname{cl}\bigl(\mathrm{CH}^r(X)\otimes\mathbf Z_2\bigr).}{}

On the geometric finite-descent lattice \(L\) of a K\"{u}nneth block use \(F=q^{-r}P_q\). By \S{}4 this is \(\tau^{-1}\) on \(L\), so \(L^{F^j}\) is the prescribed target over \(k_j\) and transfer acts there by \(\sum_{i=0}^{j-1}F^i\). Either generator gives this sum. One can compute transfers on geometric cycles by flat base change. We may extend all coefficient modules to \(R=W(\mathbf F_4)\) by faithful flatness, including the kernels and the images of the cycle maps. This coefficient extension does not change the ground field. Suppress origin and unit factors.

By \S{}\S{}3--4 every nonzero block is balanced in each ordinary class and has an even number of supersingular slots. The ordinary part contributes a sign to \(F\). Indeed, two consistently oriented ordinary roots in the same quadratic field have identical ideals. Their ratio is a unit and hence \(\pm1\), since 2 splits in that field. Thus every geometric ordinary pair is available over \(k_2\). In a block without supersingular slots, transfer from \(k_2\) suffices.

\subsection*{9.1. Scalar pairs of opposite sign}

Over any square field \(K\) of characteristic two, suppose each supersingular slot has scalar Frobenius \(\pm\sqrt{|K|}\) and each sign occurs evenly often. Then the entire geometric supersingular lattice in those slots is represented over \(K\).

Indeed all supersingular elliptic curves here are geometrically isomorphic to \(C:y^2+y=u^3\). In a Weierstrass equation the absence of nonzero geometric 2-torsion forces \(a_1=0,\ a_3\ne0\) by the negation formula. After scaling to \(a_3=1\), eliminate \(A u^2+B u+D\) on the right by translating \(u\) by a root \(r\) of \(r^4+r+A+B^2=0\), shifting \(y\) by \((B+r^2)u\) in the new coordinate, then by a constant. The two scalar forms are \(C\) and \(C^-:z^2+z=v^3+d\), with \(\operatorname{Tr}_{K/\mathbf F_2}d=1\). Indeed \(\#C(\mathbf F_2)=3\), so its 2-Frobenius squares to \([-2]\). The isomorphism \(\beta(v,z)=(v,z+h)\) over \(K'=K(h)\), \(h^2+h=d\), is conjugate to \(-\beta\), reversing that scalar over \(K\). A geometric isomorphism between forms with equal scalar Frobenius is defined over \(K\) by Frobenius equivariance, as is every endomorphism of either scalar form.

By \S{}4 take products of geometric mixed divisors over matchings. Pairs of equal signs descend individually. The number of opposite-sign pairs is even. On \(Y=C\times C^-\) over \(K'\) let \(D\) be the graph of \(\beta\) minus the two origin axes. It suffices to descend \(D\boxtimes D\) in Chow. Indeed every nonzero mixed Hom class for an opposite-sign pair is obtained in cohomology by pulling \(D\) back by \(1\times a\) for an endomorphism \(a\) of \(C^-\), since the mixed map is \(-\beta a\) in the convention of \S{}3. These pullbacks are finite flat over \(K\) and may be chosen independently. Permute the slots and take products.

Here is the integral descent on \(S=Y^2\). Let \(\gamma\) generate \(\operatorname{Gal}(K'/K)\), and let \(N\) denote the constant quadratic norm on functions. Put \(a=u+v\). Then \(\operatorname{div}(a)=D+\gamma D\) since the affine equation gives the two distinct graphs and each coordinate has a double pole at its origin. Put \(t=u/v\). We have

\dispeq{v^3=N(z+h),\qquad u^3+v^3=N(y+z+h).}{}

Thus \(v,t^3+1\) are norms, and \(t+1\) has the norm class of \(a\).

For \(s\in K\setminus\{0,1\}\) choose \(c\) with both \(1/(1+c)\) and \(1/(1+cs)\) of absolute trace one. Each condition selects \(|K|/2\) points on the projective line, omitting \(0,\infty\) because the field degree is even. The sets intersect, avoiding both poles. Then

\dispeq{b_s=\frac{t^2+t+1}{c(t+1)}}{}

is a norm since \(t^3+1\), constants and squares are norms. Both \(b_s+1\) and \(b_s+s\) have class \(a\). Their numerators are \(t^2+(1+cj)t+(1+cj)\), \(j=1,s\). The trace condition gives conjugate roots over \(K'\), so these numerators are norms.

On \(S_{K'}\) write \(M=\bigoplus_P\kappa(P)^\times\) over prime divisors, additively, and \(B=\ker(\partial:M\to Z^2)\) for the divisor boundary. The tame symbol

\dispeq{T_P(g,h')=(h'^{\,v_P(g)}/g^{\,v_P(h')})|_P}{}

lies collectively in \(B\). In a regular local ring of codimension two, factor into units and primes. Units contribute no divisor and distinct primes contribute opposite lengths of the same quotient. Equal primes give one. For functions over \(K\), the bracket \([g,h']\) of this symbol in \(B^\gamma/(1+\gamma)B\) is bilinear, alternating, killed by two and kills norms by equivariance. Steinberg follows by checking valuations of \(g,1-g\), including equal poles since the sign is one. Applied to \(g/h'\) it gives \([g,h']=[g-h',gh']\) for distinct nonzero arguments.

On the two separate factors take \(x=b_s,\ w=1+b_{1+s}\), respectively. At \(i=0,1,s\), the norm classes of \(x+i\) are \(0,a_1,a_1\) and those of \(w+i\) are \(a_2,0,a_2\), using additive notation. Sum the bracket identity on these three pairs. Its right sides cancel since \(x-w\ne0\) is common and each class occurs twice. Hence \([a_1,a_2]=0\), so \(T(a_1,a_2)=(1+\gamma)b\) for \(b\in B\).

Put \(a_2\) on \(D_1\) and \(a_1\) on \(-D_2\) with multiplicities to obtain \(\alpha\in M\). The supports from separate factors meet properly, giving

\dispeq{(1+\gamma)\alpha=T(a_1,a_2),\qquad
 \partial\alpha=D_1\gamma D_2-\gamma D_1D_2 .}{}

Thus \(\alpha-b=(1-\gamma)h_0\) in \(M\), directly on exchanged components and by Hilbert 90 on fixed ones. There \(\gamma\) acts nontrivially on constants, and for a norm-one \(w'\ne1\) take \((1+w')/\gamma(1+w')=w'\). Consequently \(-D_1\gamma D_2+\partial h_0\) is an invariant integral cycle representing \(D_1D_2\). It descends since finite separable constant extension splits primes into single orbits with multiplicity one. This proves the scalar assertion.

\subsection*{9.2. Reduction to one case}

If \(f\) is even we may first base change by degree three. Transferring back a representative of twice a restricted class gives six times the original class, and three is a unit. By \S{}6, before cubing the normalized supersingular Frobenii have trace \(0,\pm1,\pm2\) and determinant one. Cubing gives either a scalar sign or a matrix of square \(-1\). If \(m\) slots have square \(-1\) then \(F^2=(-1)^m\). Odd \(m\) gives no invariants by torsion freeness. For even \(m\), over the quadratic extension of the new ground field there are evenly many slots of each scalar sign and all ordinary pairs are available. The scalar assertion gives the full lattice there. Transfer gives the required multiple.

Now let \(f\) be odd. In each supersingular slot divide \(P_q\) by \(2^{(f-1)/2}\). By \S{}6 the resulting matrix has determinant two and trace \(0,\pm2\). For trace zero call it \(Z\). Otherwise change its sign if necessary to get \(Y\) of trace two. Use the basis \(x=a,\ y=Zx\) or \(x=a,\ y=Yx\) starting with \S{}4's \(a,b\). Then

\dispeq{Zx=y,\quad Zy=-2x,\qquad Yx=y,\quad Yy=-2x+2y,\qquad
 I=Y-1,\quad Y^2=2I,\quad I^2=-1 .}{}

To justify the bases, rational linear operators commuting with \(\Phi\) in \S{}4's basis have matrix

\dispeq{\begin{pmatrix}v&-2\sigma(w)\\w&\sigma(v)\end{pmatrix},
 \qquad v,w\in R[1/2].}{}

This follows by applying \(\Phi\) to both columns. The two terms of the determinant have different valuation parity. Valuation one forces \(v\in2R,\ w\in R^\times\). In \(2n\) supersingular slots the extended lattice is

\dispeq{L=\bigoplus_{\text{words }w} 2^{(n-h(w))_+}R w,\qquad h(w)=\#y,\qquad t_+=\max(t,0).}{}

Indeed \S{}4's complementary coefficients separate over \(R\otimes_{\mathbf Z_2}R=R\times R\). Both basis changes and their inverses cost a factor two for each lowering of height. We suppress the ordinary tensor factor, on which \(F\) acts by a sign and which is fully available over \(k_2\).

If a \(Z\)-slot occurs, \(F\) exchanges the two summands distinguished just by its letter. This is an integral exchange since \(F\) is a lattice automorphism. Hence for \(Fz=z\), writing \(v\) for the component with letter \(x\), one has \(F^2v=v\) and \(z=(1+F)v\). The already proved square-field case over \(k_2\) represents \(2v\) there, giving \(2z\) by transfer.

\subsection*{9.3. Odd field degree with no zero trace}

Let \(2s>0\) be the number of supersingular slots. With all signs absorbed in \(\epsilon\) we have

\dispeq{F=\epsilon\,2^{-s}Y^{\otimes 2s},\qquad T=F^2=I^{\otimes 2s},\qquad T^2=1.}{}

Let \(U=L^T\), and let \(B_2\subset U\) be generated by matching products of pairs fixed over \(k_2\), including the ordinary factor. Every element of \(L\) is represented over \(k_4\) by \S{}4, since \(F^4=1\) also on each relevant pair.

For \(u\in U\) let \(c(u)\) be the reduction of height-\(s\) coefficients modulo two. Identify a word there with the exterior monomial on its \(y\)-positions in \(V=\mathbf F_4^{2s}\). Write \(e=\sum e_j\), \(d=\iota_{e\cdot-}\) for contraction and \(b=e\wedge-\). We claim

\dispeq{U/(1+T)L\xrightarrow[\quad c\quad]{\sim}
      C=\ker d\cap\ker b\ \subseteq\ \Lambda^s V .}{}

In the weighted basis \(\delta=1+\bar T\) strictly increases distance from height \(s\). Indeed \(Ix=-x+y,\ Iy=-2x+y\). A term with \(i\) raises and \(j\) lowerings from height \(h\) costs

\dispeq{j+(s-h)_+-(s-h-i+j)_+}{}

powers of two. Apart from the cancelled diagonal, only pure lowering survives below the center and pure raising above it, with either possible at the center. The first steps are \(d,b\), respectively. This shows that norms have zero center and the center of a fixed vector lies in \(C\).

For a fixed vector with zero center modulo two, eliminate its coefficients modulo two at heights \(s-1,\ldots,0\) in turn. Each current layer is \(d\)-closed by the fixed equation. Subtract a lifted \((1+T)\)-image from one step higher using exactness of contraction. Any new upper terms do not affect the elimination. On the adjusted vector \(u\), the one-slot projector \(P:x\mapsto x,\ y\mapsto x\) now gives \(Pu\in L\), as the missing factors of two for lowering at or below the center are supplied by even coefficients. Direct multiplication gives \(TPT^{-1}=1-P\), hence \(u=(1+T)Pu\).

Conversely start with a middle layer in \(C\). Its \(\delta\)-image has distance at least two and is a cycle since \(\delta^2=0\). At the first nonzero distance its lower and upper parts are \(d\)-closed and \(b\)-closed. Correct from one distance nearer the center and iterate to obtain a mod-two cycle. Both complexes are exact on the full exterior algebra, by wedging or contracting with \(e_1\) as appropriate. For an integral lift \(a\), both \((a\pm Ta)/2\) belong to \(L\). On one slot \(H:x\mapsto x,\ y\mapsto2x-y\) preserves the weights, anticommutes with \(T\) and preserves middle coefficients modulo two. Thus

\dispeq{(a+Ta)/2 + H(a-Ta)/2}{}

is fixed and has the prescribed center. This proves the claim.

On \(C\), \(F\) acts by taking complements \(*\). Lower inputs cannot reach height \(s\) since every \(x\) becomes \(y\). Higher inputs supply a spare two, and at the center only the complement survives. We show

\dispeq{\ker(1+*)\subseteq c(B_2)+(1+*)C .}{}

Put \(W=\langle e,e_{2s}\rangle^\perp\). Then \(C=e\wedge\Lambda^{s-1}W\) by writing \(e^\perp=\langle e\rangle\oplus W\). A symplectic basis of \(W\) is

\dispeq{E_j=e_1+\cdots+e_{2j},\qquad G_j=e_{2j}+e_{2j+1},\qquad 1\le j<s .}{}

The two families are isotropic and \(E_i\cdot G_j=\delta_{ij}\). On these monomials after the initial \(e\), the star takes the complement of the set of symplectic partners. Indeed \(a\wedge *v=(a\cdot v)\mathrm{vol}\) with the determinant pairing. Test against \(a=e_{2s}\wedge a_0\), \(a_0\in\Lambda^{s-1}W\), using the displayed basis together with \(e,e_{2s}\), of determinant one over \(\mathbf F_2\). Exchanged monomials contribute only norms to the fixed part. The fixed monomials choose one of each pair.

Each such monomial is a perfect matching product of brackets. Set \(E_0=0,E_s=e\). For successive selected \(E\)-indices \(a<b\), including the endpoints, replace \(E_b\) in descending order by

\dispeq{E_b+E_a+\sum_{j=a+1}^{b-1}G_j=e_{2a+1}+e_{2b}.}{}

All added nonzero factors were already present. Together with the intervening \(G_j\) these brackets pair the interval. Each bracket lifts to \(y_i x_j-x_i y_j\), fixed by \(I\otimes I\) since \(\det I=1\), and available over \(k_2\) by the integral divisor theorem. This proves the inclusion, also for \(s=1\).

For \(z\in L^F\), lift the inclusion using the isomorphism just proved. We get

\dispeq{z=b_2+(1+F)u+(1+T)a,\qquad b_2\in B_2,\quad u\in U,\quad a\in L .}{}

Applying \(1+F\) and using \(F^2u=u\) gives the exact identity

\dispeq{2z=(1+F)b_2+(1+F)(1+T)(u+a).}{}

These are transfers from \(k_2\) and \(k_4\), respectively. Faithful flatness now gives the assertion over \(\mathbf Z_2\). \(\square\)

\section*{10. Conclusion and limits}

The two arguments give \(2\Delta_r(d)[2^\infty]=0\) by the cokernel identification in Theorem 2. This proves Theorem 3. A uniform annihilator of six permits nonzero cokernels at 2 and 3. We do not infer general surjectivity over the prescribed field at either of those primes. Nor do these statements compute the kernel of the cycle map or describe full arithmetic \'{e}tale or syntomic cohomology.

\section*{Contributions and AI use}
\begingroup\hyphenpenalty=10000\exhyphenpenalty=10000\emergencystretch=1.5em
\noindent Dr Raj Kadiwar initiated and directed the research programme, established its objectives and commissioned independent critical assessments of the mathematical arguments.\par
\smallskip\noindent OpenAI Codex contributed to discovery, developed proofs and drafted the paper. Google Gemini checked the moving argument in odd characteristic and the argument for pairs of negative classes.\par
\smallskip\noindent Anthropic Claude studied the exponent. Earlier work with Claude on Artin-Schreier covers recorded the scalar norm identity in Section 9.1. Codex deduced descent from that identity and developed the proof. Codex GPT-6.3 Astra checked the characteristic-two argument. Computations on lattices alone do not verify descent.\par
\smallskip\noindent The author has reviewed the manuscript but has not personally verified every technical proof. Independent specialist verification and full formal verification remain outstanding.
\par\endgroup
\par\addvspace{1.4\baselineskip}
\noindent\begin{minipage}{\linewidth}
\footnotesize\raggedright
\textsc{Dr Raj Kadiwar}\enspace\textperiodcentered\enspace Independent Researcher, London, United Kingdom\par
\href{mailto:\CorrespondenceEmail}{\CorrespondenceEmail}\enspace\textperiodcentered\enspace
\href{\ResearcherORCID}{ORCID 0009-0004-8999-0262}\par
\smallskip
This preprint and its \LaTeX{} source are licensed under
\href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}.
Third-party material is excluded.\par
\end{minipage}
\end{document}